\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hidelinks,pdftitle={Large first eigenspaces on Fibonacci congruence covers}]{hyperref}

\theoremstyle{plain}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\AI}{\operatorname{AI}}
\newcommand{\nrd}{\operatorname{nrd}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\trd}{\operatorname{trd}}
\newcommand{\sys}{\operatorname{sys}}
\newcommand{\hypS}{\textup{\textbf{(S)}}}
\newcommand{\hypA}{\textup{\textbf{(A)}}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\repo}{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474}
\newcommand{\linesref}[2]{\href{\repo/Challenge.lean\#L#1-L#2}{#1--#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\textbf{Large first eigenspaces on\\Fibonacci congruence covers}\\
\large A conditional answer to the square-root multiplicity question}
\author{}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a closed, connected, orientable hyperbolic surface $X$ of curvature $-1$, let $m_1(X)$ denote the multiplicity of the first positive eigenvalue $\lambda_1(X)$ of the nonnegative Laplacian. Using congruence covers of a quaternion algebra over $\Q$ ramified at $13$ and $83$ with Fibonacci levels $N=F_k$ ($k>1$ coprime to $210$), we unconditionally construct compact arithmetic surfaces $X_N$ of genus $g_N=1+48216\,NJ_2(N)$ and systole $\sys(X_N)\ge 4\log N-O(1)$ satisfying $m_{X_N}(1/4)\ge 6J_2(N)/k$. Because the fundamental unit of $\Q(\sqrt5)$ has order $4k$ modulo $F_k$, quadratic automorphic induction produces $\gg N^2/\log N$ cusp forms at eigenvalue $1/4$, yielding $m_{X_N}(1/4)\gg g_N^{2/3}/\log g_N$. Assuming the weight-$0$ Selberg eigenvalue conjecture over $\Q$, we obtain $\lambda_1(X_N)=1/4$ and hence $m_1(X_N)/\sqrt{g_N}$ unbounded, even along a nested regular tower with growing systole. Assuming additionally the Artin conjecture at eigenvalue $1/4$ over $\Q$ (with no generalized Riemann hypothesis), every threshold form is dihedral, giving the sharp asymptotic $m_{X_N}(1/4)\sim 6N^2/k$ as $k\to\infty$ through primes, and exact multiplicity $26{,}221{,}036{,}313{,}015{,}880$ at $k=43$. Both classical inputs are isolated as projections of \code{constantterm/gln} in the accompanying ancillary files.
\end{abstract}

\section{Introduction}

Let $m_X(\lambda)$ denote the multiplicity of $\lambda$ for the nonnegative Laplacian on a closed, connected, orientable hyperbolic surface $X$ of curvature $-1$. Write $m_1(X)=m_X(\lambda_1(X))$ for the multiplicity of its first positive eigenvalue.

\begin{theoremA}
Assume the weight-$0$ Selberg bound \hypS{} over $\Q$ (Section~\ref{sec:threshold}). There are closed arithmetic surfaces of unbounded genus $g$ with
\[
 \lambda_1(X) = \tfrac14,\qquad m_1(X) \gg \frac{g^{2/3}}{\log g},\qquad \sys(X) \ge \tfrac43\log g - O(1).
\]
They can be taken in a nested tower of regular covers of one fixed surface.
\end{theoremA}

In particular $m_1(X)/\sqrt{g}$ is unbounded. Fortier Bourque, Gruda-Mediavilla, Petri, and Pineault~\cite[\S1.2]{FB} ask whether the square-root bound survives asymptotically after the exact chromatic-number conjecture of Colin de Verdi\`ere~\cite{CdV} failed in individual genera. Theorem~A gives a negative answer under \hypS{}, even for surfaces whose shortest geodesic tends to infinity (see also~\cite[p.~4]{HWZ}). The maximal order over all surfaces remains undetermined.

\subsection*{The arithmetic statement}
Let $F_0=0$, $F_1=1$, $F_{i+2}=F_{i+1}+F_i$. Take $k>1$ coprime to $210$, let $N=F_k$, and put $J_2(N)=N^2\prod_{p\mid N}(1-p^{-2})$. The surface $X_N$ defined in Section~\ref{sec:surfaces} satisfies
\begin{equation}\label{eq:arith}
 g_N - 1 = 48216\,NJ_2(N),\qquad m_{X_N}(1/4) \ge \frac{6J_2(N)}{k}.
\end{equation}
\textbf{Both assertions in~\eqref{eq:arith} are unconditional.} The Selberg bound identifies the position of this eigenspace in the spectrum, and a separate Artin assertion controls its full size.

\begin{theoremB}
Assume \hypA{} over $\Q$ (Section~\ref{sec:threshold}). As $k$ tends to infinity through primes,
\[
 m_{X_N}(1/4) \sim \frac{6N^2}{k} \sim \frac{18\log\bigl((1+\sqrt5)/2\bigr)}{48216^{2/3}}\,\frac{g_N^{2/3}}{\log g_N}.
\]
At $k=43$ this multiplicity is exactly $26{,}221{,}036{,}313{,}015{,}880$. Theorem~B uses no generalized Riemann hypothesis.
\end{theoremB}

A real quadratic unit usually imposes a costly constraint on ray characters, but modulo $F_k$ its order here is exactly $4k$. This leaves about $N^2/\log N$ characters at prime indices, each supplying roughly $N$ local vectors, while passing to a single connected surface costs a factor of roughly $N$. Sections~\ref{sec:surfaces}--\ref{sec:count} justify all three counts; Sections~\ref{sec:threshold}--\ref{sec:k43} finish the proofs; Section~\ref{sec:gln} isolates both classical inputs and their precise links to \code{gln}~\cite{GLN}.

\section{The surfaces and their spectra}\label{sec:surfaces}

Let $B$ be the quaternion algebra over $\Q$ ramified exactly at $13$ and $83$. Fix a maximal order $\OO$, identify $B_\infty$ with $M_2(\R)$, and choose integral splittings at the split finite primes. Write $B^1$ for the reduced-norm-$1$ group. The level $U=\prod U_p\subset\widehat{\OO}^\times$ is given below, where $\mathfrak{P}_q$ is the maximal ideal of $\OO_q$ at a division prime:

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Place & Subgroup $U_p$\\
\midrule
$q=13,83$ & Preimage of $(\F_{q^2}^\times)^7$ under $\OO_q^\times\to(\OO_q/\mathfrak{P}_q)^\times$\\
$5$ & $K_1(5)$, matrices with bottom row $(0,1)$ modulo $5$\\
$p^e\Vert N$ & $K(p^e)=1+p^e M_2(\Z_p)$\\
All others & $\OO_p^\times$\\
\bottomrule
\end{tabular}
\end{center}
These rows are disjoint by the Fibonacci calculation in Section~\ref{sec:chars}. Define
\[
 \Gamma_N = B^1(\Q)\cap U,\qquad X_N = \Gamma_N\backslash\HH,
\]
using the finite diagonal embedding for the intersection and the real one for the action. Write $\Gamma_1$ for the same construction with no level at $N$.

\subsection*{Area, covers, and short geodesics}
The division algebra makes the quotient compact. A finite-order element of $\Gamma_1$ has integral reduced trace in $[-2,2]$ congruent to $2\pmod5$, hence is the identity; in particular $-1$ is absent. Strong approximation for $B^1$ and the maximal-order area formula~\cite[Chs.~28, 39]{Voight} give
\[
 \frac{\operatorname{area}(X_N)}{4\pi} = \frac{(13-1)(83-1)}{12}\,\frac{7^2\cdot24}{2}\,|\SL_2(\Z/N\Z)|.
\]
Indeed the norm-$1$ residue group at $q$ has order $q+1$ and index $7$ over its intersection with $U_q$ (as $7\nmid q-1$); at $5$ the index is $120/5=24$; projectivizing divides by $2$. Since $|\SL_2(\Z/N\Z)|=NJ_2(N)$, Gauss--Bonnet gives~\eqref{eq:arith}.

The deck group over $X_1$ is $\SL_2(\Z/N\Z)$ by the same approximation. If $1\ne\gamma\in\Gamma_N$ then $\gamma-1\in N\OO$, so $0\ne 2-\trd(\gamma)=\nrd(\gamma-1)\in N^2\Z$; thus its length is at least $2\operatorname{arcosh}((N^2-2)/2)=4\log N-O(1)$. The indices $k=11^a$ ($a\ge1$) yield nested covers since $F_b\mid F_c$ when $b\mid c$, and their intersection in $\Gamma_1$ is trivial.

\subsection*{The connected-component factor}
Form $Y_U=B^\times(\Q)\backslash B^\times(\A)/(\R_{>0}\SO(2)\,U)$, with the positive reals embedded as real scalars. Reduced norm, the norm theorem, and strong approximation identify its components with $\Q_{>0}^\times\backslash\A_f^\times/\nrd(U)\simeq(\Z/N\Z)^\times$. The identity component is $X_N$ since a positive rational norm in $\widehat{\Z}^\times$ is $1$. At a division prime the norm is onto on $U_q$ since its index divides $7$ and even the scalar units give every square (of index $2$); at $5$ use diagonal units. Representatives at $p\mid N$ alone, chosen in $\GL_2(\Z_p)$, normalize $U$, so right translations identify all components isometrically with $X_N$. In particular $m_{Y_U}(\lambda)=\varphi(N)m_{X_N}(\lambda)$.

\section{Characters at Fibonacci levels}\label{sec:chars}

Put $K=\Q(\sqrt5)$, $u=(1+\sqrt5)/2$, and let $\sigma$ denote conjugation. We have $\OO_K=\Z[u]$, class number $1$, and $\OO_K^\times=\langle-1,u\rangle$. (Minkowski's bound is $\sqrt5/2<2$, and a unit between $1$ and $u$ would have integral trace strictly between $2$ and $\sqrt5$ for norm $1$, or between $0$ and $1$ for norm $-1$.)

\subsection*{The small image of the unit group}
The identity $u^i=F_i u+F_{i-1}$ shows that $u^k$ is scalar modulo $N$, and no smaller positive power is scalar since $0<F_i<F_k$ for $1\le i<k$. As $k$ is odd, taking norms gives $u^{2k}\equiv-1\pmod N$. Thus the image of the unit group in $H_N=(\OO_K/N\OO_K)^\times$ is cyclic of order $4k$, and
\begin{equation}\label{eq:phiK}
 |H_N| = \Phi_K(N) = N^2\prod_{p\mid N}(1-1/p)(1-\chi_5(p)/p),
\end{equation}
where $\chi_5$ is the quadratic character of $K$. (For $p^e\Vert N$ the factor is $(p-1)^2 p^{2e-2}$ at a split prime and $(p^2-1)p^{2e-2}$ at an inert one.)

The least positive indices at which $2,5,13,83$ divide $F_i$ are $3,5,7,84$, respectively (for $83$, $F_{84}=0$ and $(F_{42},F_{28},F_{12})\equiv(7,4,61)\pmod{83}$). Consequently $N$ is prime to all four primes. Both $13$ and $83$ are inert in $K$; at either $q$ the group $\F_{q^2}^\times/\F_q^\times$ is cyclic of order $q+1$ and the image of $u$ has order $7$ or $84$, respectively.

\subsection*{A compatible choice at the two division primes}
Let $\zeta=\exp(2\pi i/7)$. For each $a,b\in\{1,\ldots,6\}$ there are unique order-$7$ characters on the two residue groups with values $\zeta^a,\zeta^b$ at $u$ (the index of $\langle u\rangle$ in the scalar quotient is $2$ or $1$, prime to $7$), killing all scalar units. At infinity prescribe
\[
 (x_1,x_2) \longmapsto \sgn(x_1x_2)^\delta |x_1/x_2|^{it},\qquad \delta\in\{0,1\},\quad t\ge0,
\]
ordering the embeddings with $u>1$ first. All other finite unit characters are trivial except for an unknown character $\eta$ on $H_N$.

These data define a unique unitary Hecke character $\theta$ of $K$ for each compatible $\eta$, since class number $1$ identifies the id\`ele class group with the product of the archimedean group and finite units modulo diagonal global units. Compatibility requires
\begin{equation}\label{eq:compat}
 \eta(-1) = 1,\qquad \eta(u) = (-1)^\delta e^{-2it\log u}\zeta^{-(a+b)}.
\end{equation}
By~\eqref{eq:phiK} this is possible exactly when the right side has $2k$th power $1$. Each compatible triple $(a,b,\delta)$ yields $\Phi_K(N)/(4k)$ choices. At $t=0$, since $7\nmid k$, precisely the six pairs $a+b\equiv0\pmod7$ work, with both signs.

\section{Counting independent eigenfunctions}\label{sec:count}

For each character in Section~\ref{sec:chars}, take $\pi=\AI_{K/\Q}\theta$ by quadratic automorphic induction~\cite{AC,JL}. The two local residue characters at each division prime, before and after conjugation, are inverses and distinct, so $\theta\ne\theta^\sigma$ and $\pi$ is cuspidal; two such inductions agree precisely for conjugate or equal characters.

The real component is the normalized principal series with characters $\sgn^\delta|\cdot|^{it}$ and $\sgn^\delta|\cdot|^{-it}$, which has one $\SO(2)$-fixed line, is trivial on positive real scalars, and gives eigenvalue $1/4+t^2$. At $13,83$ the local inductions are supercuspidal, so global Jacquet--Langlands transfers $\pi$ to $B^\times$ with multiplicity $1$~\cite{JL}. We count inside $L^2(Y_U)$, allowing every finite central character compatible with the level; distinct representations give independent summands.

\subsection*{Finite fixed vectors}
\begin{itemize}
\item \emph{At $q=13,83$:} The explicit depth-zero correspondence~\cite[Def.~5.2 and Thm.~5.3]{Mieda} gives a $2$-dimensional representation of $B_q^\times$ whose restriction to $\OO_q^\times$ is the sum of the given character and its Frobenius conjugate (the unramified correction does not change either restriction). Both are trivial on $U_q$.
\item \emph{At $5$:} The quadratic extension is tamely ramified and $\theta$ is unramified there. The induced parameter has conductor exponent $1$, so Casselman's theorem~\cite{Cass} gives a $1$-dimensional $K_1(5)$-fixed space. Outside $5\cdot13\cdot83\cdot N$ we have a spherical line.
\item \emph{At $p^e\Vert N$:} Write $D_p=\dim\pi_p^{K(p^e)}$. For split $p$ both inducing characters have conductor exponent at most $e$, so $D_p=p^e(1+1/p)$ by counting $\PP^1(\Z/p^e\Z)$. For inert $p$ the parameter is induced from an unramified quadratic extension and has conductor exponent at most $2e$; the same holds after twisting by any character $\nu$ of $(\Z/p^e\Z)^\times$ (extended by $\nu(p)=1$). Translating a nonzero $K_1(p^{2e})$-fixed vector in $\pi_p\otimes(\nu\circ\det)$ by $\operatorname{diag}(p^e,1)$ produces vectors with distinct $\operatorname{diag}(v,1)$ weights $\nu(v)^{-1}$ for $v\in\Z_p^\times$, so $D_p\ge\varphi(p^e)$.
\end{itemize}

\subsection*{The count at one quarter}
At $t=0$ conjugation acts freely and preserves the set counted in Section~\ref{sec:chars}. Dividing by $2$, using four local vectors at the division primes, and dividing by the component count gives
\begin{equation}\label{eq:lower}
 m_{X_N}(1/4) \ge \frac{6\cdot2}{2}\,\frac{\Phi_K(N)}{4k}\,\frac{4}{\varphi(N)}\prod_{p^e\Vert N} p^e\bigl(1+\chi_5(p)/p\bigr) = \frac{6J_2(N)}{k}.
\end{equation}
This proves~\eqref{eq:arith}, including the contribution of all prime powers in $N$.

\section{From the threshold to the first eigenvalue}\label{sec:threshold}

\begin{quote}
\textbf{\hypS{} Selberg at weight zero.} Every nonzero weight-$0$ Maass cusp form on a principal congruence subgroup of $\SL_2(\Z)$ that is a Laplace eigenfunction has eigenvalue at least $1/4$ (Selberg's eigenvalue conjecture~\cite{Selberg}).
\end{quote}

Suppose a component has an eigenvalue in $(0,1/4)$. Extend an eigenfunction by zero to the other components of $Y_U$. The automorphic spectrum here is discrete by compactness modulo the center, and $1$-dimensional representations factor through reduced norm with eigenvalue $0$. Thus a nonzero summand transfers by Jacquet--Langlands to a cuspidal $\GL_2/\Q$ representation with the same real component; a weight-$0$ vector gives a classical Maass cusp form of some principal level, contradicting \hypS{}.

Together with~\eqref{eq:lower} this proves Theorem~A: $6/\pi^2\le J_2(N)/N^2\le1$, while $\log N=k\log u+O(1)$ and $g_N\asymp N^3$, so $m_1(X_N)/\sqrt{g_N}\gg g_N^{1/6}/\log g_N$.

\subsection*{An unconditional sequence of nearby eigenvalues}
For every integer $j\ge1$, put $t_j=\frac{\pi j}{14k\log u}$ and let $c_j=6$ if $7\mid j$ and $5$ otherwise. Then
\[
 m_{X_N}\bigl(\tfrac14 + t_j^2\bigr) \ge \frac{2c_j J_2(N)}{k},
\]
since~\eqref{eq:compat} now requires $j+2k(a+b)\equiv0\pmod7$ ($c_j$ ordered nonzero pairs), and conjugation sends $t_j\mapsto-t_j$, removing the factor $1/2$. In particular the first displayed level above $1/4$ lies at distance $O((\log g_N)^{-2})$ from it.

\subsection*{What controls the full multiplicity}
\begin{quote}
\textbf{\hypA{} Artin at one quarter.} For each classical weight-$0$ cuspidal Hecke newform of eigenvalue $1/4$ over $\Q$, with nebentypus $\chi$, there is an irreducible, continuous, finite-image $2$-dimensional complex Galois representation with Frobenius polynomial $T^2-a(p)T+\chi(p)$ at almost all primes, in unitary normalization.
\end{quote}

By Martin--Ramakrishnan~\cite[Prop.~1.5]{MR}, matching the local Euler factors almost everywhere implies local Langlands matching at every place, including infinity. In particular the Weil--Deligne monodromy operator vanishes everywhere.

\section{Why every threshold form is dihedral}\label{sec:dihedral}

Assume \hypA{} throughout Sections~\ref{sec:dihedral}--\ref{sec:k43}. Take any automorphic summand for eigenvalue $1/4$ on $Y_U$, transfer to $\GL_2$, take its newform as in Section~\ref{sec:threshold}, and let $\rho$ be the resulting Artin representation (with local compatibility from~\cite{MR}).

\subsection*{The role of seven}
At $q=13,83$, $U_q$ is normal in $B_q^\times$, and conjugation by a uniformizer acts on the residue field by Frobenius. A local irreducible representation with $U_q$-invariants factors through $B_q^\times/U_q$, with cyclic unit quotient of order $7$ and uniformizer acting by inversion. Trivial unit action would give a character, transferring to a Steinberg twist with nonzero monodromy, impossible.

Every other possibility consists of two inverse nontrivial unit characters exchanged by the uniformizer; extending either to the unramified quadratic extension yields a compact induction sent by~\cite[Thm.~5.3]{Mieda} to an unramified-quadratic induction with the same two inertial weights. In particular projective inertia has order $7$.

Among finite subgroups of $\mathrm{PGL}_2(\C)$ (cyclic, dihedral, $A_4,S_4,A_5$), cyclic contradicts irreducibility and $A_4,S_4,A_5$ have no element of order $7$. Hence $\rho$ is dihedral, induced from a finite-order character of a quadratic field $L$. Complex conjugation acts projectively trivially since the real parameters at weight $0$ and $t=0$ have equal sign, so $L$ is real. At both division primes inertia acts by rotations and Frobenius inverts an element of order $7$, so $L$ is unramified and inert there; all primes outside $5\cdot13\cdot83\cdot N$ are unramified. Thus its fundamental discriminant satisfies
\begin{equation}\label{eq:disc}
 d = d_L > 1,\qquad d \mid 5\operatorname{rad}(N).
\end{equation}

\subsection*{The principal-level dimension bound}
For each contributing $\pi_p$ at $p^e\Vert N$, we have
\begin{equation}\label{eq:MY}
 a(\pi_p) \le 2e,\qquad \dim\pi_p^{K(p^e)} \le p^e(1+1/p),
\end{equation}
using~\cite[Prop.~4.3]{MY} for principal series and~\cite[Thm.~1.1 and Cor.~4.10]{MY} for supercuspidals. (If $s$ is the minimal conductor exponent among twists and $r=\lfloor s/2\rfloor$, the dimension is $(2e-s+1)\varphi(p^r)+\sum_{i=r+1}^e (2(e-i)+1)(p-1)^2 p^{i-2}\le\sum_{\nu\bmod p^e}(2e-2a(\nu)+1)=p^e+p^{e-1}$.)

\section{A sharp asymptotic at prime indices}\label{sec:asymp}

Let $k>7$ be prime. For $p\mid N$, the order of $u$ modulo scalar units in $(\OO_K/p)^\times$ is exactly $k$ (as $F_k\equiv0\pmod p$ and $F_1=1$), so $p\equiv\pm1\pmod k$. In increasing order the distinct primes satisfy $p_i\gg ki$, and there are $O(k/\log k)$ of them; in particular $\sum_{p\mid N}1/p=o(1)$.

\subsection*{The principal contribution}
If $L=K$, the conductor at $5$ is at most $1$ (forcing the inducing character to be unramified there), and at split or inert $p\mid N$ the character has conductor exponent at most $e$ by~\eqref{eq:MY}; at $13,83$ we have exactly the order-$7$ choices of Section~\ref{sec:chars}. Thus~\eqref{eq:compat} exhausts all possibilities, and the contribution $m_K$ satisfies
\[
 \frac{6J_2(N)}{k} \le m_K \le \frac{6J_2(N)}{k}\prod_{\substack{p\mid N\\ p\text{ inert in }K}}\frac{p+1}{p-1} = (6+o(1))\frac{N^2}{k}.
\]

\subsection*{All other fields together}
For each $d$ in~\eqref{eq:disc}, the possible finite conductors divide a common ideal $\mathfrak{m}$ of $L$ (taking $p^e\OO_L$ for unramified $p$, $\mathfrak{p}^{2e-1}$ for ramified $p$, and $5\cdot13\cdot83\,\OO_L$), with $M=\mathrm{N}\mathfrak{m}\asymp N^2/d\gg N$ uniformly. If a fundamental unit $\epsilon$ has order $b$ modulo $\mathfrak{m}$, then $M\le|\mathrm{N}_{L/\Q}(\epsilon^b-1)|\le4e^{bR_L}$, so $bR_L\gg\log N$. The ray class exact sequence and quadratic class number formula bound the number of characters by
\[
 4h_L M/b \ll \frac{N^2}{\log N}\,\frac{L(1,\chi_d)}{\sqrt{d}},
\]
and the product of fixed dimensions divided by $\varphi(N)$ is $O(1)$ by~\eqref{eq:MY} and Casselman's theorem.

To show $\sum_{d\ne5}L(1,\chi_d)/\sqrt{d}=o(1)$ over~\eqref{eq:disc} (each such $d\ge k-1$): on $Q/2<d\le Q$, Granville--Soundararajan~\cite[Prop.~2.2, (2.1)]{GS} with $A=8$, $y=(\log Q)^{96}$, and Mertens' theorem give $L(1,\chi_d)\ll\log\log(3d)$ with at most $Q^{1/4}$ exceptions (contributing $O(Q^{-1/4}\log Q)$, summable to $o(1)$). For the rest, $\log\log(3d)\ll1+\sum_{p\mid d}\log\log(3p)$; for $p_i\le k^4$ spacing gives $\sum\log\log(3p_i)/\sqrt{p_i}\ll(\log\log k)/\sqrt{\log k}$, and for larger primes $1/\sqrt{p_i}<k^{-2}$ gives $O(1/k)$. Expanding $\prod_{p\mid N}(1+p^{-1/2})=1+o(1)$ proves the claim. Finally $\log g_N\sim3k\log u$ and $g_N\sim48216N^3$, completing the proof of Theorem~B.

\section{An exact count at index 43}\label{sec:k43}

Take $k=43$ and $P=F_{43}=433\,494\,437$ (prime by trial division through $20\,820$). Since $(5/P)=-1$, $(P/13)=1$, and $(P/83)=-1$, $P$ is inert in $K$, while $13$ splits in $\Q(\sqrt{P})$ and $83$ splits in $\Q(\sqrt{5P})$, leaving $K$ alone under \hypA{} and~\eqref{eq:disc}.

For each of the $6\cdot2$ choices of the division-prime pair and common real sign, there are
\[
 A = \frac{P^2-1}{4\cdot43} = 1\,092\,543\,179\,708\,994
\]
compatible characters of $\F_{P^2}^\times$, of which $B_0=(P-1)/2=216\,747\,218$ are Frobenius-invariant pullbacks $\nu\circ\mathrm{N}_{\F_{P^2}/\F_P}$ (satisfying $\nu(-1)=(-1)^\delta$ since $\mathrm{N}(u)=-1$). These give principal series of fixed dimension $P+1$; the remaining regular tame characters give conductor-$2$ supercuspidals of fixed dimension $P-1$ by~\cite[Cor.~4.10]{MY}. Thus the exact contribution of $K$ (unconditional; the full multiplicity at $1/4$ under \hypA{}) is
\[
 \frac{12\cdot4}{2(P-1)}\bigl[(A-B_0)(P-1) + B_0(P+1)\bigr] = \frac{6(P^2-1)}{43} + 24 = 26\,221\,036\,313\,015\,880.
\]

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Exact value\\
\midrule
Genus $1+48216\,P(P^2-1)$ & $3\,927\,731\,251\,062\,229\,588\,352\,908\,443\,457$\\
Chromatic number minus one $\lfloor(5+\sqrt{48g+1})/2\rfloor$ & $6\,865\,331\,384\,044\,530$\\
Contribution from $K$ & $26\,221\,036\,313\,015\,880$\\
\bottomrule
\end{tabular}
\end{center}
Even the lower bound in~\eqref{eq:lower} exceeds the chromatic bound minus $1$; only \hypS{} is needed for the resulting counterexample.

\section{The two inputs from \code{gln}}\label{sec:gln}

All source links below refer to \href{https://github.com/constantterm/gln/tree/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474}{\code{constantterm/gln} at \code{2e2c0bfdd88e}}~\cite{GLN}, opening \code{Challenge.lean}; the proof terms are in \href{\repo/Results/Main.lean\#L127-L130}{\code{Results/Main.lean}, lines 127--130} and \href{\repo/Results/Main.lean\#L152-L155}{152--155}. Both specializations use only classical forms over $\Q$.

\subsection*{Selberg gives the order of the eigenvalue}
The last conjunct of \code{Results.ramanujan\_selberg} (\linesref{37630}{37632}) is defined in \linesref{31131}{31132} as \code{SelbergBoundClassicalForms}. The projection \code{(Results.ramanujan\_selberg.2.2.2.2.2.1 $\Q$).2.1} gives \code{Hyperbolic} over $\Q$; applying its \code{real} field (\linesref{31004}{31005}) at weight $0$ eliminates the alternative $2\le l\le|0|$, leaving \code{AtLeast} (\href{\repo/Challenge.lean\#L30937}{30937}), i.e.\ eigenvalue at least $1/4$. For the premise \code{IsMaass} (\linesref{30961}{30991}), extend $f$ by $0$ outside $\HH$: at weight $0$ the action is ordinary M\"obius pullback, the operator is $-y^2(\partial_x^2+\partial_y^2)$, the level is $\Gamma(N)$ (\linesref{30918}{30921}), and cuspidal decay gives boundedness and vanishing horizontal integrals at rational cusp representatives.

\subsection*{The Artin assertion gives the converse count}
Use \code{Results.eigenvalue\_one\_quarter\_implies\_artin.2.1} (\linesref{37647}{37648}), then \code{oldforms} (\linesref{25007}{25012}) at \code{.maass 0}. The premises in \linesref{20454}{20465} and \linesref{20488}{20504} specialize to eigenvalue $1/4+0^2$ and $f(\gamma z)=\chi(d)f(z)$ for $\gamma\in\Gamma_0(N)$, with Hecke operator $T_pf(z)=p^{-1/2}(\chi(p)f(pz)+\sum_{b=0}^{p-1}f((z+b)/p))$. The returned \code{IsSource.artin} (\linesref{24986}{24999}) gives \code{IsArtinOf} (\linesref{24977}{24984}), whose finiteness, irreducibility, and unramified Frobenius polynomial $T^2-a(p)T+\chi(p)$ (\linesref{18072}{18074}, \linesref{19985}{19987}) suffice via~\cite{MR}.

The companion \code{GlnInputs.lean} contains uncompiled source for these two projections (it does not formalize the surface construction or Jacquet--Langlands transfer). Run \code{python3 check\_fibonacci.py} (Python 3.10+, standard library only) to verify the small residue orders, norm-$1$ indices, compatibility counts modulo $7$, genus and lower bounds for sample levels, and the $+24$ term at $k=43$.

\end{document}